\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sparse interpolation of Abel transitions and the o-minimal two-group question},pdfauthor={Etsuo Kato}}
\newcommand{\tightlist}{\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}}
\newcommand{\statement}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\begin{document}
\renewcommand{\labelitemi}{\(\bullet\)}
\renewcommand{\S}{\ensuremath{\mathsection}}
\begin{center}
{\LARGE\bfseries Sparse interpolation of Abel transitions\\[4pt]
and the o-minimal two-group question\par}
\medskip
{\large Etsuo Kato}\par
\smallskip
1 January 2027
\end{center}
\begin{abstract}
We give two conditional criteria for failure of multiplication in the ordered additive real group expanded by a transition between analytic Abel coordinates. An o-minimal interpolation of its unit profiles defines the exponential and a successor on the samples. We show that such a base cannot be levelled. If it is exponentially bounded, the samples are sparse and the transition does not define multiplication. Interpolation of the iterates on a whole interval yields a half-iterate in the base and an Abel coordinate in its Pfaffian closure. If the orbit is sparse, the base fails closure under asymptotic integration and we obtain a negative instance of the o-minimal two-group question. Independently, after removal of the periodic phase, we prove an integer sparsity lemma and classify recovery of multiplication under an o-minimality hypothesis. For the map \(x\mapsto e^x-q\) with \(q\le1\), the standard orbit interpolant is definable in an o-minimal structure by a theorem of Chernikov, Kaplan and Padgett. Sparsity in the reduct naming the interpolant remains open. Neither criterion yields an unconditional counterexample.

\end{abstract}

\section{Two conditional tests for multiplication}\label{two-conditional-tests-for-multiplication}

An Abel transition defines the integers on its time line. Does it also define ordinary multiplication there? We study two ways that multiplication could fail. The first uses an o-minimal real field to interpolate a discrete sequence of profiles. The second removes the limiting periodic displacement and studies the resulting expansion of the ordered additive group before adjoining the integers. The two o-minimality assumptions concern different structures.

Let \(I=(c,\infty)\) be a common invariant ray for \(E_p(x)=e^x-p\) and \(E_q(x)=e^x-q\) with \(p\ne q\), so \(E_p(I),E_q(I)\subseteq I\). Let \(A,B\) be real analytic on a neighborhood of \([c,\infty)\) with positive derivatives on \(I\) and \[
A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1\qquad (x\in I).
\] Write \(X=B^{-1}\), \(H=A\circ X\) on \(B(I)\) and \(\mathcal M=(\mathbb R,<,+,H)\). Only the graph of the partial function \(H\) is named. The endpoint values \(A(c),B(c)\) are finite. Iterating the equations shows that both ranges are unbounded above, so they are open right rays. Definability allows parameters. We distinguish the time line of \(\mathcal M\) from the interpreted numerical real exponential field \(K\) of \cite[Lemma~1 and Theorem~2]{G3}. All statements about numerical values in \(K\) use the external slope identification. An equation on a tail need only hold for all sufficiently large arguments.

\begin{itemize}
\tightlist
\item
  By \cite[Theorem~6.6]{T}, as applied in \cite[\S~1]{G} and \cite[\S~1]{G3}, \(H(t)=t+P(t)+o(1)\) with a continuous one-periodic \(P\) that is nowhere real analytic because \(p\ne q\). In particular \(P\) is nonconstant. The time integers are definable by \cite[Proposition~1.2]{G}.
\item
  \cite[Theorem~3]{G3} supplies definable maps \(U,Y\) to \(K\) with \(U=X+o(1)\) and \(Y\) an increasing homeomorphism between tails.
\item
  \cite[Theorem~7]{G3} gives the numerical constants \(p,q\) and a time map \(T(t)=H^{-1}(H(t-1)+1)\) satisfying \(X(Tt)=X(t)+q-p\). Put \(a=|q-p|\) and choose \(R=T\) or \(T^{-1}\) so that \[
  X(Rt)=X(t)+a.
  \] The chosen map is increasing and exceeds the identity on a tail.
\end{itemize}

\subsection{Inputs and notation}\label{inputs-and-notation}

Write \(Q(t)=H(t)-t\) and \(\rho=Q-P\). The phase is definable in \(\mathcal M\) by taking the limit of \(Q(t+n)\) along the time integers.

\statement{Lemma~1.1 (tail estimates).} Put \(\delta=p-q\), \(L_p(x)=\log(x+p)\) and \(g_k=L_p^{\circ k}\circ E_q^{\circ k}\) on a sufficiently late ray. Then \(g_k\) converges smoothly on compact intervals to an increasing map \(g\) with \(g'>0\), \(g\circ E_q=E_p\circ g\) and \(g(x)=x+\delta e^{-x}+o(e^{-x})\). For every sufficiently large integer \(n_0\), \(x=X(n_0+\theta)\) and \(0\le\theta\le1\), \[
Q(n_0+k+\theta)=A(g_k(x))-n_0-\theta,\qquad
P(\theta)=A(g(x))-n_0-\theta. \tag{1.1}
\] For \(C=A,B\) one has \(x^{-2}\ll C'(x)\ll x^{-1}\) and \((\log C')'=O(1/x)\). With \(x=X(t)\), \[
\rho(t)\sim-\delta A'(x)e^{-x},\qquad
\rho'(t)\sim\delta A'(x)e^{-x}X'(t).
\]

\noindent\emph{Proof.} By \cite[Lemma~4.2]{G}, \(H(t+k)-k\) converges smoothly on compact intervals to \(\alpha(t)=t+P(t)\) with \(\alpha'>0\). Thus \[
g_k(x)=A^{-1}(H(B(x)+k)-k)\longrightarrow g(x)=A^{-1}(\alpha(B(x))).
\] Indeed the arguments of \(A^{-1}\) differ from \(B(x)\) by a uniformly bounded amount on a late ray. Applying \(E_p^{\circ k}\) to the inverse expression gives \(E_q^{\circ k}(x)\), justifying every inverse branch. This proves (1.1) and the conjugacy by unit translation.

Write \(r=p\) or \(q\) according to \(C\). Differentiating gives \[
C'(E_r(x))=e^{-x}C'(x),\qquad
(\log C')'(E_r(x))=e^{-x}((\log C')'(x)-1).
\] Propagating from a late compact fundamental interval bounds both \(C'\) and \(|(\log C')'|\) above, hence both are \(O(1/x)\) by one more step. Also \(E_r(x)^2e^{-x}\ge x^2\) eventually, so \(x^2C'(x)\) stays bounded away from zero.

Let \(u(x)=\log(1+\delta e^{-x})\). The first term of the telescoping sum for \(Q(t)-P(t)\) is \(Q(t)-Q(t+1)=D_0(x)\), where \[
D_0(x)=A(x)-A(x+u(x)).
\] The logarithmic derivative bound gives \(A'(x+v)/A'(x)=1+O(|v|/x)\) for \(|v|\le1\). Since \(u\sim\delta e^{-x}\) and \(u'\sim-\delta e^{-x}\), we get \(D_0\sim-\delta A'e^{-x}\) and \(D_0'\sim\delta A'e^{-x}\). At \(x_j=X(t+j)\) the summand and its time derivative are together \(O(x_j^2 e^{-x_j})\) because \(X'(t+j)=1/B'(x_j)\). For \(j\ge1\) the sum of these bounds is \(O(e^{-E_q(x)/2})\) since \(x_{j+1}\ge x_j+1\) eventually. This justifies termwise differentiation locally uniformly and proves both equivalents. Finally \(A(g(x))=A(x+u(x))+O(e^{-E_q(x)/2})\). The lower derivative bound first places \(g(x)\) within one unit of \(x+u(x)\), then gives \(g(x)=x+u(x)+o(e^{-x})\).\nobreak\quad\hfill\(\square\)

\textbf{Sparsity and growth.} An expansion is \emph{exponentially bounded} if every definable unary tail function is eventually bounded in absolute value by some finite iterate of \(\exp\). Call \(E\subseteq\mathbb R\) \emph{sparse} in \(\mathcal S\) if \(f(E^d)\) is nowhere dense for each \(d\ge1\) and each \(\mathcal S\)-definable \(f:\mathbb R^d\to\mathbb R\). For an o-minimal expansion of the ordered additive real group and such an \(E\), every unary set definable after naming all subsets of all powers of \(E\) has interior or is nowhere dense \cite[Theorem~A]{FM01}. See also \cite[Fact~7.1]{FHW}.

\textbf{Companion results.} We write \(\mathrm{Mult}\) for definability of time multiplication, \(\mathrm{Coord}\) for definability of \(X\) into \(K\) on a tail, and \(\mathrm{Trans}\) for the existence of a definable solution \(V(Rt)=V(t)+a\) into \(K\) on a tail.

Let \(\mathcal F\) expand the ordered real field by equality of \(A\)-differences and of \(B\)-differences on \(I\), and by \(B^{-1}\circ A\) on \([A^{-1}(n_0),A^{-1}(n_0+1)]\). Let \(\mathrm{Int}_{\mathcal F}\) mean that this field expansion defines the integers. We use \cite[Theorem~A]{G47} in Proposition~3.1 for \(\mathrm{Coord}\iff\mathrm{Trans}\) and \(\mathrm{Mult}\iff(\mathrm{Trans}\land\mathrm{Int}_{\mathcal F})\).

A nontrivial eventually invariant set has both membership values arbitrarily late and has the same membership at \(t\) and \(Rt\) for all sufficiently large \(t\). If it is definable and has constant membership on an open interval within the invariant ray, the last sentence of the statement of \cite[Corollary~2.3]{G47} gives multiplication without \cite{HW}.

\subsection{Organization}\label{organization}

Proposition~2.6 extracts a successor and the exponential from a profile interpolant. Theorem~1 concerns interpolation of iterates on a whole interval. With the additional hypotheses in (OI), Proposition~2.3 gives profile interpolation. Theorem~1 gives an Abel coordinate in the Pfaffian closure. Proposition~3.3 describes the consequences for growth and asymptotic integration. Corollary~3.4 explains why sparsity in the original base would then answer the two-group question negatively. Section 4 gives an independent criterion using integer images in ordered groups. Proposition~2.2 and Theorem~2 use \cite{G47} only for the additional conclusions about invariant sets. The final transfer in Proposition~3.1 also uses \cite{G47}.

\section{A conditional route to a negative answer}\label{a-conditional-route-to-a-negative-answer}

Let \(\mathcal M_{\mathrm{an}}\) add all restricted analytic maps on compact boxes to \(\mathcal M\). Only compact restrictions are named, so definability of global multiplication remains a separate question.

\statement{Lemma~2.1.} For fixed \((p,q)\) the structures \(\mathcal M_{\mathrm{an}}\) obtained from admissible coordinates are interdefinable with parameters.

\noindent\emph{Proof.} If tildes denote a second pair, then \(\alpha=\widetilde A\circ A^{-1}\) satisfies \(\alpha(t+1)=\alpha(t)+1\) on a tail. The analytic displacement on one closed unit interval and time integers define it on that tail. The same holds for \(\beta=\widetilde B\circ B^{-1}\). Use \(\widetilde H=\alpha\circ H\circ\beta^{-1}\) there. Parametrize the bounded initial graph by \((\widetilde B(x),\widetilde A(x))\) on a compact interval with the excluded endpoint removed. Reverse the roles to conclude.\nobreak\quad\hfill\(\square\)

\statement{Proposition~2.2.} Suppose an o-minimal real field expansion \(\mathcal S\) containing the restricted analytic functions admits a strictly increasing sequence \(w_k\to\infty\) with range \(\Omega\) sparse in \(\mathcal S\). Suppose there is one \(\mathcal S\)-definable function \(G\) with \[
G(\theta,w_k)=H(n_0+k+\theta)-n_0-k\qquad(0\le\theta<1,\ k\ge0).
\] Then \(\mathcal M_{\mathrm{an}}\) does not define multiplication. For every admissible pair with these parameters the original structure defines neither multiplication nor a nontrivial eventually invariant set.

\noindent\emph{Proof.} Expand \(\mathcal S\) by all subsets of all powers of \(\Omega\). By \cite[Theorem~A]{FM01} every definable unary set has interior or is nowhere dense. Code integers by sign and \(w_{|j|}\) for an integer \(j\), using one sign at zero. Every integer relation is now available on these codes. Code each time by its integer code and its fractional part in \([0,1)\). Order is lexicographic using the coded integer order and addition uses one carry. The values of \(G\) at the samples are uniformly bounded by the phase asymptotic and compactness. Thus only finitely many carries are needed to code \(H\) on the tail. The initial graph is handled as in Lemma~2.1. The graph of each restricted analytic map on its compact box is bounded in both inputs and outputs. It meets only finitely many tuples of integer slices. On each tuple translate by the fixed integer offsets and use the original restricted graph in \(\mathcal S\). A zero extension outside the box is coded separately. Multiplication would define the rationals in the zero integer slice, contradicting \cite{FM01}. Apply Lemma~2.1 to transfer the coding to every admissible pair. A definable set dense and codense on a time interval would yield such a set in an open fractional subinterval of one integer slice, also impossible by \cite{FM01}. Thus a nontrivial invariant set would have an interval of constant membership on the invariant ray. This contradicts the last sentence of \cite[Corollary~2.3]{G47} together with failure of multiplication, without~using~\cite{HW}.\nobreak\quad\hfill\(\square\)

\statement{Hypothesis~(OI).} Put \(w_k=X(n_0+k)\) for \(k\ge0\) and \(J=[w_0,w_1]\). For sufficiently large \(n_0\), choose a compact interval \(J'\) containing \(J\) in its interior and lying on the increasing tail of \(g\) from \S~1.1. The interval condition in Theorem~1 holds because \(I\) is forward invariant and \(E_q^{\circ k}(x)=X(B(x)+k)\to\infty\) for every \(x\in I\). Assume an o-minimal expansion of the real field contains restricted analytic functions, \(\exp\), the tail of \(g\), and a function \(\Psi\) satisfying \[
\Psi(w_k,x)=E_q^{\circ k}(x)\qquad(x\in J',\ k\ge0).
\] Assume also that this expansion is exponentially bounded.

\statement{Proposition~2.3.} Hypothesis~(OI) implies the hypotheses of Proposition~2.2.

\noindent\emph{Proof.} The set \(\Omega=\{w_k:k\ge0\}\) is an increasing unbounded orbit of \(E_q\), whose iterates are cofinal by \(E_q^{\circ 2}>\exp\) eventually. Restrict to a late ray or extend monotonically below it. By \cite{MT} a countable definable unary set in the expansion by this orbit is a finite union of discrete sets. Each discrete subset of the line is nowhere dense, so this applies to each image required in Proposition~2.2.

For \(x=X(n_0+\theta)\) solve for \(z\in g(J')\) in \[
g(\Psi(w,g^{-1}(z)))=\Psi(w,x).
\] At \(w=w_k\) the left side equals \(E_p^{\circ k}(z)\) by conjugacy. Its unique solution is \(g_k(x)\) for all sufficiently large \(k\), uniformly since \(g_k\to g\) on \(J\) and \(g(J)\) lies in the interior of \(g(J')\). Use the unique solution where it exists and a fixed default elsewhere, requiring all terms to be defined. Set \(G=A(z)-n_0\) at these samples by (1.1), using only compact restrictions of \(X,A\). Patch the finitely many earlier samples separately by restricted analytic functions.\nobreak\quad\hfill\(\square\)

\statement{Remark~2.4 (necessary identities).} In any o-minimal expansion defining the exponential and the indicated orbit interpolant, the set of \(w\) for which \[
\Psi(E_q(w),x)=E_q(\Psi(w,x))\qquad\text{for every }x\in J'
\] with both sides defined contains the unbounded sequence \(w_k\). It therefore contains a ray. The same argument forces \(\Psi(w,w_0)=w\) and strict increase in \(x\) throughout \(J'\) on a common tail. These are identities on a continuum of parameters. The compact estimates in \S~1.1 establish neither joint o-minimality on this tail nor the growth bound. No counterexample has been constructed.

\statement{Proposition~2.5 (a test for any profile interpolation).} Assume only the o-minimal base with restricted analytic functions and the uniform sample formula for \(G\) in Proposition~2.2. For each fixed time term made from real constants, parameters, rational linear combinations and \(H\), the number of connected components of each level on its domain in a unit interval is bounded uniformly in the level, interval and parameters.

\noindent\emph{Proof.} Work on one integer cell with fractional input \(\theta\). Inductively represent a subterm on finitely many pieces as an integer offset plus a uniformly bounded member of a fixed \(\mathcal S\)-definable family. The domains of the pieces are also members of fixed definable families. Integer offsets are external and constant on each piece. For linear combinations absorb the fractional part of the combined offset as one parameter. For \(H\), split by the integer part of the input, which has uniformly many possibilities on each piece. Above \(n_0\) use the appropriate sample as a parameter in \(G\), restricting its output to a fixed bound valid at all samples. Below \(n_0\) use the bounded initial graph and exclude inputs outside the domain. This induction needs no definable selection of sample indices. O-minimal uniform finiteness of components applied to each resulting level family gives the assertion, using at most two adjacent cells and the endpoints.\nobreak\quad\hfill\(\square\)

This tests fixed terms, not arbitrary quantified formulas. Unbounded component counts would obstruct this interpolation even without the sparsity requirement.

\statement{Proposition~2.6 (successor and growth forced by the profiles).} Under only the interpolation assumptions of Proposition~2.5, the base defines the exponential and a tail function taking \(w_k\) to \(w_{k+1}\) for all large \(k\). If the base is exponentially bounded, the sparsity assumption in Proposition~2.2 follows.

\noindent\emph{Proof.} Put \(n=n_0+k\). The sample formula is \(G(\theta,w_k)=\theta+Q(n+\theta)\). The limit of \(G(\theta,w)-\theta\) as \(w\to\infty\) exists for each \(0\le\theta<1\) by o-minimality and the known subsequence, and equals \(P(\theta)\). Write \[
D(\theta,w)=G(\theta,w)-\theta-P(\theta),\qquad
d(w)=D(0,w),\qquad d_1(w)=\lim_{\theta\uparrow1}D(\theta,w).
\] These are definable on the required tails, since finite existence of the last limit holds at every sample. Then \(d(w_k)=\rho(n)\) and \(d_1(w_k)=\rho(n+1)\). By Lemma~1.1 these are eventually strictly monotone sequences tending to zero. Thus \(d\) is eventually strictly monotone and continuous, and \(d^{-1}\circ d_1\) gives the successor on late samples. The domain condition holds on a ray since it holds at the samples. We do not infer that the sample set itself is definable.

To recover the exponential let \(\lambda(w)=-\partial_\theta^+ D(0,w)/d(w)\), defined and positive eventually by the sample test. With \(x=X(n)\) we have \(\lambda(w_k)\sim X'(n)\) by the first-term estimates for \(\rho,\rho'\) in Lemma~1.1. For fixed \(z\ge0\), \[
X(n+z/\lambda(w_k))=x+z+o(1).
\] Indeed \(X''/(X')^2=-(\log B')'(X)=O(1/X)\), so \(1/X'\) changes by \(O(z/(x\lambda(w_k)))\) over the interval. Integration proves the assertion. Consequently \[
\lim_{w\to\infty}D(z/\lambda(w),w)/d(w)=e^{-z}.
\] At the samples this follows from \(\rho\sim-\delta A'(X)e^{-X}\) and the logarithmic derivative bound on \(A'\). For all \(w\) it follows by unary o-minimality, since \(\lambda(w)\to\infty\) by the same principle. This defines the exponential by taking reciprocals and reflecting.

Now \(U_0(w)=-\log|d(w)|\) is an increasing tail homeomorphism and \(U_0(w_k)=x+O(\log x)\). Conjugating the successor by \(U_0\) gives a definable function \(\sigma\) mapping \(y_k=U_0(w_k)\) to \(y_{k+1}\). At these samples \(\sigma(y_k)>\exp(y_k/2)\) eventually, hence the inequality holds on a tail. In particular \(\sigma\) is eventually strictly increasing and \(\sigma^{\circ2}>\exp\) eventually. In an exponentially bounded base, \cite{MT} gives sparsity of the late \(y_k\) orbit as in \S~2 above. Pull back by \(U_0^{-1}\), extending it arbitrarily off its tail. Finitely many early samples cause only finitely many lower-dimensional cases with those entries fixed as parameters. This proves the claim.\nobreak\quad\hfill\(\square\)

Thus in the exponentially bounded case it suffices to interpolate the profiles on any increasing unbounded sequence. For a prescribed sequence \(w_{k+1}=\exp(w_k)\) the extracted successor must equal \(\exp\) on a tail by o-minimality. This conclusion does not identify a two-variable interpolant \(\Psi\) as in Hypothesis~(OI).

\statement{Proposition~2.7 (obstruction to levelled growth).} Under the hypotheses of Proposition~2.5 the base is not levelled in the sense of Marker and Miller \cite{MM}. More precisely, for each fixed \(0<\theta<1\) there is a definable germ \(\tau_\theta\) above the identity such that for each \(\ell\in\mathbb Z\) and each fixed integer \(m\ge1\) with \(m-\ell\ge1\), \[
\log^{\circ m}\tau_\theta(y)-\log^{\circ(m-\ell)}y
\longrightarrow
\begin{cases}
+\infty & \ell\le 0,\\
-\infty & \ell\ge 1.
\end{cases} \tag{2.1}
\]

\noindent\emph{Proof.} Use \(D,U_0,y_k\) from Proposition~2.6 and put \[
\tau_\theta(y)=-\log|D(\theta,U_0^{-1}(y))|.
\] The base defines the logarithm by Proposition~2.6. At \(y_k=U_0(w_k)\) the expression inside the absolute value is \(\rho(n+\theta)\), where \(n=n_0+k\). It is nonzero for all large \(k\) by Lemma~1.1. Thus the definable domain contains a ray. Since \(-\log|\rho(t)|=X(t)-\log A'(X(t))-\log|\delta|+o(1)\), the two bounds on \(A'\) give \[
y_k=X(n)+O(\log X(n)),\qquad
\tau_\theta(y_k)=X(n+\theta)+O(\log X(n+\theta)).
\] In particular \(\tau_\theta\) tends to infinity by o-minimal monotonicity, so each fixed number of logarithms is eventually defined.

For \(v\to\infty\) one has \(\log(v+O(\log v))=\log v+O((\log v)/v)\). The exact recurrence gives \[
\log X(s)=X(s-1)+\log(1-qe^{-X(s-1)})=X(s-1)+o(1).
\] Each further logarithm preserves an additive \(o(1)\) error at an argument tending to infinity. Induction for fixed \(m,\ell\) therefore gives \[
\begin{aligned}
\log^{\circ m}\tau_\theta(y_k)&=X(n+\theta-m)+o(1),\\
\log^{\circ(m-\ell)}y_k&=X(n+\ell-m)+o(1).
\end{aligned}
\] The difference is \((\theta-\ell)X'(\xi_k)+o(1)\) for intermediate \(\xi_k\to\infty\). Here \(X'=1/B'(X)\to\infty\) by Lemma~1.1 and \(\theta-\ell\ne0\). For each fixed pair the left side of (2.1) is a definable unary function and hence has an extended real limit. The sample limit determines it. This argument requires neither definability of the sequence nor uniformity in the indices. Taking \(\ell=0,m=1\) shows \(\tau_\theta(y)>y\) eventually.

For a germ above the identity, levelled growth would give a shift making the absolute difference at most one eventually for each sufficiently large \(m\) \cite[introduction]{Bag}. Equation~(2.1) also excludes asymptotic equivalence of any shifted iterated logarithms. Indeed one more logarithm would turn a ratio tending to one into a difference tending to zero, which persists under further logarithms. This argument also covers integer iterates interpreted with \(\log^{\circ(-1)}=\exp\) by taking enough additional logarithms.\nobreak\quad\hfill\(\square\)

\section{Interpolation and the two-group question}\label{interpolation-and-the-two-group-question}

Miller and Starchenko \cite{MS03} ask whether an ordered group on the line definable in an \mbox{o-minimal} expansion of the real exponential field must be definably isomorphic there to the additive group. We give two implications in different structures. The second concerns the specific orbit interpolation of \S~2. It imposes no such conclusion on an arbitrary choice of samples in Proposition~2.2.

\subsection{A single difference relation}\label{a-single-difference-relation}

For an increasing continuous unbounded coordinate \(b\) on a ray, let \(\mathrm{Eq}_b\) denote equality of its differences. Write \([y,z]_b\) for the \(\mathrm{Eq}_b\)-class of \((y,z)\), representing \(b(y)-b(z)\). The ordered difference group \(G_b\) has a definable presentation on the line. Fix an anchor \(z\) and represent a nonnegative difference by \((z+x,z)\) for \(x\ge0\) and a negative one by \((z,z-x)\) for \(x<0\). Addition is definable by representing two differences successively as \(b(u)-b(v)\) and \(b(v)-b(s)\) with \(b(v)\) sufficiently large and using \(b(u)-b(s)\) for their sum. This gives an order-preserving parametrization with continuous group operations in the order topology. Its external identification with addition is \(\phi(x)=\operatorname{sgn}(x)(b(z+|x|)-b(z))\). Any order-preserving isomorphism to addition is a positive multiple of \(\phi\) by monotone additivity. In particular its definability with parameters is equivalent to that of \(b\), since \([y,z]_b\) can be evaluated at every input \(y\).

\statement{Proposition~3.1.} Suppose \(q\le1\). In the ordered real field expanded by \(\mathrm{Eq}_B\) alone the following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(B\) is definable numerically.
\item
  \(G_B\) is definably order-isomorphic to addition.
\item
  A single definable unary function eventually dominates \(x\mapsto B^{-1}(nB(x))\) for each fixed positive integer \(n\).
\item
  There is a definable eventually differentiable \(h\) with \(h'\sim B'\).
\end{enumerate}

Any of these gives \(\mathrm{Int}_{\mathcal F}\) for every admissible partner \(A\), hence \(\mathrm{Mult}\iff\mathrm{Trans}\iff\mathrm{Coord}\). The symmetric statement holds for \(A\) when \(p\le1\).

\noindent\emph{Proof.} For \(q\le1\), \(E_q(x)>x\) for \(x>0\) and all positive orbits escape. Extend \(B\) to positive inputs by \(B(E_q^{\circ j}(x))-j\) for any sufficiently large locally fixed \(j\). The Abel equation makes the formulas agree and preserves analyticity and positivity of the derivative. By \cite[Theorem~1.1]{CKP} the real field with restricted analytic functions and this extension on \([1,\infty)\) is o-minimal. Any remaining bounded initial graph on \(I\) is restricted analytic by the endpoint assumption. Hence the single-relation reduct is o-minimal. In it the difference \(B(E_q(z))-B(z)\) at a fixed anchor names the unit difference, so the unique \(y\) with \(B(y)-B(x)\) equal to that difference is \(E_q(x)\). This defines \(\exp\) on a ray and thus everywhere by a fixed translation for positive inputs and reciprocation for negative inputs.

The presentation gives (1) equivalent to (2), and (1) implies (4). Under (4), integration of the two derivative inequalities gives \(h\sim B\) since \(B\to\infty\). The increasing tail inverse satisfies \(h^{-1}(x)\ge B^{-1}(x/2)\) eventually. By Lemma~1.1, \(B(x)=O(\log x)\), so \(x/2\ge nB(x)\) eventually for each fixed \(n\). Thus \(h^{-1}\) itself witnesses (3). Compare \cite[Proposition~2]{MS03} on asymptotic integration.

For (3) use the argument of the lemma in \cite{MS03}. In the displayed presentation the map \(x\mapsto f(z+x)-z\) on a positive tail, for a witness \(f\) to (3), dominates every positive scalar map in the external difference coordinate. Indeed for each scalar choose a larger integer and absorb the constant \(b(z)\), here with \(b=B\). Every ordered group automorphism is such a scalar map. Thus the induced expansion of the ordered group is not linearly bounded. By \cite[Theorem~A]{MS98} it defines a field with that group addition. The definable field isomorphism result \cite{OPP}, as applied in \cite{MS03}, identifies it with the real field definably. This gives (2), reversing sign if necessary. Finally apply \cite[Proposition~6.1]{G47} in the larger structure.\nobreak\quad\hfill\(\square\)

\subsection{Rigidity of the orbit interpolation}\label{rigidity-of-the-orbit-interpolation}

\statement{Theorem~1.} Fix \(w_0=X(n_0)\) for a sufficiently large integer \(n_0\) and put \(w_k=E_q^{\circ k}(w_0)\) for \(k\ge0\). Let \(J'\) be a compact interval containing \(J=[w_0,w_1]\) in its interior and contained in a forward invariant ray in \(I\) on which every orbit of \(E_q\) tends to infinity. Suppose an o-minimal real field expansion \(\mathcal S\) defines \(\exp\) and \(\Psi\) satisfying \(\Psi(w_k,x)=E_q^{\circ k}(x)\) throughout \(J'\). No growth bound or conjugacy is required here. There is an increasing \(C^1\) Abel coordinate \(b\) with \(b'>0\), \(b(w_0)=0\), such that on a common tail in \(w\), \[
b(\Psi(w,x))=b(w)+b(x)\qquad(x\in J').
\] The function \(1/b'\) is definable in \(\mathcal S\) on a tail. The coordinate \(b\) is definable in its Pfaffian closure.

\noindent\emph{Proof.} At every sample the section in \(x\) is \(C^1\) near \(w_0\) with positive derivative. This property is definable in \(w\) and hence holds on a tail by o-minimality. Put \(\varphi(w)=\partial_x\Psi(w,w_0)\). At the samples the chain rule gives \(\varphi(E_q(w_k))=e^{w_k}\varphi(w_k)\). Again the equality holds on a tail. By unary o-minimal regularity we can take \(\varphi\) positive and \(C^1\) there.

By \cite{Sp} an antiderivative \(b_1\) of \(1/\varphi\) is definable in the o-minimal Pfaffian closure. Indeed its graph is a Rolle leaf of \(dy-dw/\varphi(w)=0\) on the tail strip, by the ordinary Rolle theorem applied to \(y-b_1(w)\) along paths. Then \(b_1(E_q(w))-b_1(w)\) has derivative zero and is a positive constant \(c\). Divide by \(c\), extend down across \(J'\) by a fixed finite forward iterate and subtraction of its index, and shift to \(b(w_0)=0\). One iterate index works for all of \(J'\) because the orbit of its left endpoint escapes and \(E_q\) is increasing. Thus \(b(w_k)=k\) and \(1/b'=c\varphi\) on the tail.

In this same o-minimal closure the set of \(w\) satisfying the displayed identity for \emph{every} \(x\in J'\) is definable and contains every sufficiently late sample. It contains a ray. This last application supplies uniformity in \(x\).\nobreak\quad\hfill\(\square\)

In particular with \(\beta=1/b'\) the two partial derivatives on the interior are \(\beta(\Psi)/\beta(w)\) and \(\beta(\Psi)/\beta(x)\) respectively. Two such interpolants in a common o-minimal structure agree eventually by the same sample argument. The coordinate need not be identified with the original \(B\). Indeed \(\varphi(X(t))B'(X(t))\) is one-periodic on a tail by the two derivative equations. For \(\Psi(w,x)=X(B(w)+B(x)-n_0)\) this product is \(B'(w_0)\).

\statement{Remark~3.2 (changing the expansion).} Fix an o-minimal expansion \(\mathcal S_0\) of the real exponential field. The following existence statements are equivalent, each allowing its own o-minimal expansion of \(\mathcal S_0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Such an expansion defines an interpolant as in Theorem~1.
\item
  Such an expansion defines a positive continuous tail solution of \(\varphi(E_q(w))=e^w\varphi(w)\).
\item
  Such an expansion defines a \(C^1\) Abel coordinate for \(E_q\) on a tail with positive derivative.
\end{enumerate}

The derivative calculation in Theorem~1 proves (1) implies (2). For (2) implies (3), restrict the solution to a \(C^1\) tail and integrate its reciprocal in the Pfaffian closure as above. For (3) implies (1), extend the coordinate down to \(J'\) by finitely many forward steps and normalize at \(w_0\). Then \(b^{-1}(b(w)+b(x))\) works wherever defined, in particular at every sample. For \(q\le1\) and \(\mathcal S_0=\mathbb R_{\mathrm{an},\exp}\) all three statements hold by the proof of Proposition~3.1, with \[
\Psi_B(w,x)=X(B(w)+B(x)-n_0).
\] This application makes no assertion about simultaneous definability of \(g\).

\statement{Proposition~3.3 (growth and asymptotic integration).} In the setting of Theorem~1, put \(\Omega=\{w_k:k\ge0\}\). Then the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The base \(\mathcal S\) defines a half-iterate of \(E_q\) on a tail and is not levelled.
\item
  The Pfaffian closure of \(\mathcal S\) is not exponentially bounded.
\item
  If \(\Omega\) is sparse in \(\mathcal S\), there is no \(\mathcal S\)-definable eventually differentiable \(f\) with \(f'\sim b'\). In particular \(\mathcal S\) is not closed under asymptotic integration. These conclusions also hold if \(\mathcal S\) is exponentially bounded.
\end{enumerate}

\noindent\emph{Proof.} Put \(Z=b^{-1}\). We use \(b\) and \(Z\) in external calculations and in the Pfaffian closure. We do not assume that the base \(\mathcal S\) defines them.

\textbf{(1) Half-iteration in the base.} Since \(b(w_0)=0\) and \(b(w_1)=1\), there is a unique \(x_{1/2}\in J\) with \(b(x_{1/2})=1/2\). This real number may be used as a parameter. Then \(h(w)=\Psi(w,x_{1/2})\) is definable in \(\mathcal S\) and satisfies \(b(h(w))=b(w)+1/2\) for all large \(w\). Hence \(h(w)>w\), so a second application is legitimate and \(h(h(w))=E_q(w)\) by injectivity of \(b\).

Only \(C^1\) regularity is needed for the estimates. Differentiation gives \(b'(E_q(w))=e^{-w}b'(w)\). Starting with a bound on \([a,E_q(a)]\) for sufficiently large \(a\), propagate it to all successive intervals, which cover the tail. Substituting \(w=\log(y+q)\) gives \(b'(y)=O(1/y)\). Thus \(b(y)=O(\log y)\) and \(Z'(s)=1/b'(Z(s))\to\infty\). Also \(b\to\infty\) since \(b(w_k)=k\).

For all large real \(s\), \(h(Z(s))=Z(s+1/2)\) and \(\log Z(s)=Z(s-1)+o(1)\). For the indices of (2.1), the difference there with \(h\) in place of \(\tau_\theta\) at \(y=Z(s)\) is \[
Z(s+1/2-m)-Z(s+\ell-m)+o(1).
\] By the mean value theorem its limit has the sign of \(1/2-\ell\) and infinite magnitude. Since \(Z\) covers a ray, this proves directly that \(\mathcal S\) is not levelled.

\textbf{(2) Growth in the Pfaffian closure.} The closure defines \(F(w)=Z(2b(w))\). For each fixed integer \(j\ge0\), eventually \(2b(w)>b(w)+j\), so \(F(w)>E_q^{\circ j}(w)\). Since \(E_q^{\circ2}(w)>\exp(w)\) on a forward invariant tail, monotonicity gives \(E_q^{\circ 2r}(w)>\exp^{\circ r}(w)\) there for every positive integer \(r\). Thus the closure is not exponentially bounded.

\textbf{(3) Asymptotic integration in the base.} Closure under asymptotic integration means that every eventually nonzero definable unary function admits a definable eventually differentiable function whose derivative is asymptotic to it \cite{MSp02}. See also \cite[Proposition~2]{MS03}. By Theorem~1, \(b'=1/(c\varphi)\) is definable in \(\mathcal S\) on a tail, with \(c\) the positive normalization constant in that proof. Suppose an \(\mathcal S\)-definable \(f\) satisfies \(f'\sim b'\). For each \(0<\epsilon<1\) the derivative is eventually between \((1-\epsilon)b'\) and \((1+\epsilon)b'\). Applying the mean value theorem to \(f-(1\pm\epsilon)b\) from a fixed late point and using \(b\to\infty\) gives \(f\sim b\). We give two arguments for a contradiction.

If the base is exponentially bounded, the increasing tail inverse of \(f\) is definable there. Since \(f\le 2b\) eventually and \(b(x)=O(\log x)\), \[
f^{-1}(x)\ge Z(x/2)>Z(2b(x))=F(x)
\] eventually. This contradicts exponential boundedness, regardless of whether \(F\) is definable in the base.

If \(\Omega\) is sparse in the base, then \(f(w_k)\sim b(w_k)=k\) contradicts sparsity. Indeed, extend \((u,v)\mapsto f(u)/f(v)\) by zero wherever undefined. For each \(r>0\) take \(j_k=\lfloor rk\rfloor\). Then \[
\frac{f(w_{j_k})}{f(w_k)}
=\frac{f(w_{j_k})}{j_k}\frac{j_k}{k}\frac{k}{f(w_k)}
\longrightarrow r.
\] Thus the closure of the image of \(\Omega^2\) under this one definable map contains the positive ray. This contradicts sparsity in dimension two. The indices are used only externally.

Exponential boundedness implies sparsity of \(\Omega\) by the orbit argument in Proposition~2.3 using \cite{MT}. Indeed, the orbit increases to infinity and the iterates of the definable map \(E_q\) are cofinal among definable unary functions by \(E_q^{\circ 2}>\exp\) eventually and exponential boundedness. No definability of \(g\) is needed. Thus the second argument also covers the first case and needs no growth bound.\nobreak\quad\hfill\(\square\)

\subsection{What a sparse orbit would imply}\label{what-a-sparse-orbit-would-imply}

\statement{Corollary~3.4.} If in Theorem~1 the orbit \(\Omega=\{w_k:k\ge0\}\) is sparse in \(\mathcal S\), there is a negative instance of the two-group question. In particular this follows from Hypothesis~(OI) of \S~2, even with the requirement on \(g\) removed for this implication.

\noindent\emph{Proof.} Let \(\mathcal R_b\) be the real exponential field with \(\mathrm{Eq}_b\) restricted to \([w_0,\infty)\). It is o-minimal as a reduct of the Pfaffian closure in Theorem~1. It is also definable in the expansion \(\mathcal S^\sharp\) of \(\mathcal S\) by all subsets of all powers of \(\Omega\), as we now verify without naming \(b\) there.

For \(x\ge w_0\) find consecutive samples \(w_i\le x<w_{i+1}\) and the unique \(x_0\in[w_0,w_1)\) with \(\Psi(w_i,x_0)=x\). This uses \(\Psi(w_i,x_0)=E_q^{\circ i}(x_0)\) even for the finitely many samples below the common tail. Externally \(b(x)=i+b(x_0)\) and \(0\le b(x_0)<1\). For four inputs \(x,u,y,z\) test \(b(x)+b(u)=b(y)+b(z)\). If the left index sum minus the right is \(j\), necessarily \(j\in\{-1,0,1\}\). Each such index relation on the sample codes is named. Choose \(w_*\) so late that both compositions below and either single forward or inverse step stay on the common tail of Theorem~1. The remaining test is \[
E_q^{\circ j}\big(\Psi(\Psi(w_*,x_0),u_0)\big)
=\Psi(\Psi(w_*,y_0),z_0),
\] where \(j=-1\) means one inverse step. Applying \(b\) proves equivalence, and all intermediate first arguments are late since the fractional increments are nonnegative. This defines the required relation.

A definable order isomorphism in \(\mathcal R_b\) would define \(b\) there by \S~3.1 and hence in \(\mathcal S^\sharp\). The image of \(\Omega\) under \(b\) would give the nonnegative integers, and therefore the rationals, contradicting \cite{FM01}. For Hypothesis~(OI), sparsity follows from \cite{MT} as in \S~2.\nobreak\quad\hfill\(\square\)

The growth condition concerns \(\mathcal S\), not \(\mathcal R_b\) or the expansion by \(b\). In particular \(\mathrm{Eq}_b\) itself defines \(b^{-1}(2b(w))\) with the normalized anchor. This distinction is essential in comparing \cite[Proposition~1]{MS03}. Neither the existence of such a sparse interpolation nor the unconditional definability of \(B\) in Proposition~3.1 has been established here.

\statement{Remark~3.5 (obstruction for the standard interpolant).} If \(\mathcal S\) defines the interpolant from \(B\) and the tail of \(g\), it cannot also define \(A'\) on a tail. Indeed \(B'\) would be available from \(\varphi\). By (1.1) with the starting integer chosen at each late unit cell, \(A(g(w))=B(w)+P(B(w))\). Hence \[
A'(g(w))g'(w)/B'(w)-1=P'(B(w)).
\] The right side has unbounded zeros and unbounded nonzeros, impossible for a definable function in an o-minimal structure. The derivative of \(B\circ g^{-1}\) supplied by conjugacy is a derivative of another Abel coordinate. Identifying it with \(A'\) would discard exactly this periodic factor.

\section{Removing the periodic phase and adding the integers}\label{removing-the-periodic-phase-and-adding-the-integers}

\subsection{The remaining time map}\label{the-remaining-time-map}

Set \(\alpha(t)=t+P(t)\). On a tail this is \(A\circ g\circ X\) by (1.1), so \(\alpha'>0\) everywhere by periodicity of the derivative. Its displacement is bounded. Define \(H_*=\alpha^{-1}\circ H\) on the \emph{whole} domain of \(H\). Then \[
H_*(t)=B(g^{-1}(X(t)))=t+\kappa(t),\qquad
\kappa(t)\sim-\delta B'(X(t))e^{-X(t)}
\] on a tail. Indeed Lemma~1.1 gives \(g^{-1}(x)=x-\delta e^{-x}+o(e^{-x})\) by substitution, and \((\log B')'=O(1/x)\) controls the change in \(B'\). In particular \(|\kappa|\) is eventually positive and tends to zero. Only the germ is asserted here to be independent of \(A\). Since \(\alpha\) commutes with unit shift, replacing \(H\) by \(H_*\) in \S~1 gives exactly the same \(R\).

Let \[
\mathcal R_0=(\mathbb R,<,+,H_*,P|_{[0,1]}).
\] Then \(\mathcal M\) and \((\mathcal R_0,\mathbb Z)\) are interdefinable with parameters, by \S~1 and periodic extension. Keeping the initial graph in \(H_*\) avoids any assumption that arbitrary bounded analytic graphs are available. The map \(B\circ g^{-1}\) is a smooth Abel coordinate for \(E_p\) on a tail, so the arbitrary-drift interpretation results of \cite[\S\S~2--3]{G3} apply to \(H_*\) even though the drift is zero. The interpretation uses the unit (available as a parameter) and the transition, requires only \(C^2\) regularity and does not use the time integers. These results give the numerical real exponential field and a definable increasing homeomorphism onto it by odd extension of the translated tail map, constructed anew from \(H_*\).

\statement{Remark~4.1 (a sufficient o-minimality test).} Suppose an o-minimal expansion of the real field contains all restricted analytic functions and defines \(B\) and \(g\) on tails. Then \(\mathcal R_0\) is o-minimal. Indeed it defines \(X\) on a tail, hence \(H_*\) there by the formula above. Formula (1.1) with one fixed \(n_0\) defines \(P|_{[0,1]}\) using only the compact analytic restrictions of \(X\) and \(A\) and the given \(g\). On any fixed bounded time interval, finitely many integer translates now give \(\alpha\). The bounded initial graph of \(H\) is parametrized as in Lemma~2.1, and its bounded image has bounded inverse image under \(\alpha\) because the displacement is bounded. Thus the entire graph of \(H_*\) is definable. O-minimality passes to the reduct. For \(q\le1\), \cite[Theorem~1.1]{CKP} supplies the base with \(B\) as in Proposition~3.1. The extra requirement of joint o-minimality with \(g\) remains open here. This test alone gives neither growth nor rationality of the global scalars in the reduct.

\subsection{An integer sparsity lemma}\label{an-integer-sparsity-lemma}

We give an ordered-additive argument using unit increments. It does not require differentiation in a definable field chart. All definability here allows real parameters.

\statement{Lemma~4.2.} Let \(\mathcal R\) be an o-minimal expansion of the ordered additive real group defining a positive tail function \(e(t)\to0\). Assume every definable unary function on a tail is \(rt+O(1)\) for some rational \(r\). Then for every definable \(F:\mathbb R^d\to\mathbb R\) the set \(F(\mathbb Z^d)\) is nowhere dense.

\noindent\emph{Proof.} \textbf{Step~1. Uniform control in one variable.} Fix a definable family of total functions \(h_\lambda(s)\) and set \(p_\lambda(s)=h_\lambda(s+1)-h_\lambda(s)\). We claim there are finitely many rational slopes and a uniform bound on the number of partition pieces such that on each interval piece either the length is uniformly bounded or \(h_\lambda(s)-rs\) has uniformly bounded oscillation for one of these slopes. Pieces and their endpoints can be chosen definably in the parameters. Singleton pieces are allowed.

First there is a fixed \(M\) such that intervals where \(|p_\lambda|>M\) have bounded length uniformly. Otherwise for every large \(t\) choose definably a parameter and starting point \(x\) with \(|p_\lambda|>t\) on \([x,x+t]\) and fixed sign there. The fixed sign is available by uniform finiteness, taking a longer interval first. For integer \(t\) telescoping gives \(|h_\lambda(x+t)-h_\lambda(x)|\ge t^2\), contradicting the unary hypothesis for this definable function of real \(t\). Here and below definable choice follows from cell decomposition in an ordered divisible group.

Let \(\Sigma\) be the set of \(c\in[-M,M]\) for which every neighborhood of \(c\) contains the values of some \(p_\lambda\) on arbitrarily long intervals. This condition is definable. For each such \(c\) choose definably in large real \(t\) an interval \([x,x+t]\) and parameter with \(|p_\lambda-c|<e(t)\) there. Along integer \(t\), the quotient of the endpoint difference of \(h_\lambda\) by \(t\) tends to \(c\) by telescoping. The difference itself is a definable unary function of \(t\), so \(c\) is rational. The quotient is used only externally. By o-minimality \(\Sigma\) is finite.

For any open neighborhood of \(\Sigma\) in \([-M,M]\), the remaining compact set is covered by finitely many intervals of values each of whose preimages has uniformly bounded component lengths by definition of \(\Sigma\). The number of components is uniformly bounded by o-minimality. Together with the large-value estimate this gives a uniform bound on the total length outside any fixed open neighborhood of \(\Sigma\) in the line.

Choose disjoint bounded neighborhoods of the slopes with closures meeting \(\Sigma\) only at the respective centers. Partition by these neighborhoods of \(p_\lambda\) and by monotonicity of \(h_\lambda(s)-rs\) on each corresponding piece. Outside them all pieces have bounded length. Retain only those \(s\) for which \(s+1\) still belongs to the original interval piece. The discarded part has length at most one, including when the right endpoint is excluded. We show the oscillations on the trimmed pieces are bounded. Otherwise for arbitrarily large real \(t\) choose definably \(\lambda,x<y\) in one such trimmed piece with absolute difference of \(h_\lambda-r\,\mathrm{id}\) greater than \(t\), fixing the slope and piece index by finiteness. Then \(y-x=O(t)\) by the unary hypothesis. By monotonicity the difference is bounded by the sum of \(|p_\lambda(x+j)-r|\) for \(0\le j<\lceil y-x\rceil\), since the last endpoint still lies in the original piece. Each term is bounded by the neighborhood radius. For every fixed \(\epsilon>0\) only \(O_\epsilon(1)\) terms exceed \(\epsilon\), by the length and component bounds outside smaller neighborhoods of all slopes. Thus the sum is at most \(\epsilon O(t)+O_\epsilon(1)\) with the linear constant independent of \(\epsilon\), a contradiction. This proves the claim.

\textbf{Step~2. Thin sets.} Every definable subset of \(\mathbb R^d\) of dimension less than \(d\) lies in a finite union of strips \(|\ell(x)|\le N\) for nonzero rational linear forms \(\ell\). Induct on \(d\), starting with finite sets in dimension one. By cell decomposition it suffices to treat a graph of a definable function of \(d-1\) coordinates, possibly times unused coordinates and after permutation. Indeed at the first graph coordinate of a cell extend its defining function by zero outside the base. A constant coordinate is immediate. Write the graph as \(y=h_z(s)\) with \(z\) denoting the other inputs. Apply Step~1. On a bounded-length piece, \(s\) lies within a uniform constant of a definable function of \(z\) by choice of a point of that piece. Apply induction to this latter graph in \((z,s)\) and enlarge the strip bounds by the error times the absolute last coefficient. On any other piece, \(y-rs\) lies within a uniform constant of a definable function of \(z\), by the oscillation bound. Apply induction in \((z,y-rs)\) and substitute back. The resulting rational forms are nonzero. This proves the strip assertion.

\textbf{Step~3. Integer images.} Induct on \(d\) starting with a singleton image in dimension zero. Suppose \(F(\mathbb Z^d)\) is dense in an open interval \(U\). Removing any finite collection of rational strips from the integer inputs leaves the image dense there. Indeed the integer points of each strip lie in finitely many translates of a rank \(d-1\) lattice, parametrized by integer affine maps, whose images are nowhere dense by induction.

For each \(c\in U\) the boundary of \(\{F<c\}\) has dimension less than \(d\) by o-minimality. Cover it by the strips of Step~2. Since the lists of rational forms are countable in number and strip bounds can be rounded up to integers, one fixed list with a fixed bound \(N\) works for infinitely many distinct \(c\). Outside those strips each strict sign pattern is convex, and on it the truth of \(F<c\) is constant for every such \(c\), by connectedness. Choose more thresholds than the number of patterns plus one. Density after removal gives points with images in each successive open gap between thresholds. Two gaps must use the same pattern, contradicting the intervening threshold.\nobreak\quad\hfill\(\square\)

\subsection{A conditional classification on the time line}\label{a-conditional-classification-on-the-time-line}

\statement{Theorem~2.} Suppose \(\mathcal R_0\) is o-minimal. Then \(\mathcal M\) fails to define multiplication if and only if both of the following hold in \(\mathcal R_0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every definable unary function is \(O(t)\) at positive infinity.
\item
  Every definable global scalar map \(t\mapsto rt\) has rational slope.
\end{enumerate}

When both conditions hold, \(\mathcal M\) defines no nontrivial eventually invariant set and there is a negative instance of the o-minimal two-group question. No o-minimality of \(\mathcal R_0\) is asserted.

\noindent\emph{Proof.} Under (1) each tail function \(h\) has a limiting increment \(a(v)=\lim_{t\to\infty}(h(t+v)-h(t))\) for fixed \(v\) by o-minimality. It is finite since an infinite limit would contradict linear growth by summing along a progression. This defines an additive function, monotone up to sign by eventual monotonicity of \(h\), hence \(a(v)=rv\) with \(r\) rational by (2). Telescoping unit steps gives \(h(t)/t\to r\) along integers and then everywhere by monotonicity. If \(h(t)-rt\) were unbounded, its absolute value would have an eventually increasing continuous inverse growing faster than linearly, contrary to (1). This verifies the unary hypothesis of Lemma~4.2. Take \(e=|\kappa|\) on a tail.

By \cite[Theorem~A]{FM01} for ordered additive groups, adding all subsets of all powers of the integers now leaves every definable unary set either with interior or nowhere dense. In particular \((\mathcal R_0,\mathbb Z)\) cannot define the rationals, excluding multiplication. A dense and codense set on an interval is likewise excluded, so the last sentence of the statement of \cite[Corollary~2.3]{G47} rules out nontrivial eventually invariant sets without \cite{HW}.

If (1) fails, an absolute value of a definable function eventually exceeds every integer multiple of \(t\) by o-minimality. By \cite[Theorem~A]{MS98} a compatible field multiplication is definable. This is ordinary multiplication up to a fixed positive scale since multiplication by a positive element is additive and order-preserving. The scale is removable with parameters. If (2) fails, \(\mathbb Z+r\mathbb Z\) for an irrational definable scalar is dense with unique representations ordered by \((|i|+|j|,i,j)\) lexicographically. This is a definable ordering of type \(\omega\) on a dense set, so \(\mathcal M\) is not of type A. Apply \cite[Proposition~1.2]{G} in \(\mathcal M\).

Finally transport \(\mathcal R_0\) to the numerical field by the homeomorphism of \S~4.1. This gives an o-minimal expansion of the real exponential field with the transported time group. A definable ordered isomorphism of this group with numerical addition would pull numerical multiplication back to a compatible time field, contradicting (1).\nobreak\quad\hfill\(\square\)

The positive implications already work for the germ of \(H_*\) alone, taking a fixed late restriction and assuming o-minimality for the growth argument. Irrational scalar recovery only needs the time integers in \(\mathcal M\). The converse uses the whole structure \(\mathcal R_0\), including the restricted phase. The function \(e\) in Lemma~4.2 is used only to choose shrinking tolerances in Step~1. Its eventually strictly monotone tail gives a pole by inversion. See \cite[\S~3.1, Question~3.5]{W} for the related analysis of adjoining the integers in the presence of a pole. There the general field question allows either addition or positive multiplication, which are definably isomorphic in the exponential field.

\section{What remains open}\label{what-remains-open}

A profile interpolation in an exponentially bounded base would suffice by Propositions~2.2 and 2.6. The successor recovered by Proposition~2.6 acts on a single parameter. Our argument does not extend it to the family of orbit maps required by Theorem~1. Consequently the two-group implication of Corollary~3.4 applies to the orbit hypothesis and cannot presently be inferred from profile interpolation alone.

By Proposition~2.7, any exponentially bounded base supporting profile interpolation must be non-levelled. Also the samples cannot be fast in the sense of \cite{FM05}, since the definable successor has ratio exactly one to the next sample.

For \(q\le1\) consider the reduct \((\mathbb R_{\mathrm{an},\exp},\Psi_B)\) with the standard interpolant of Remark~3.2 restricted to \(w\ge w_0\), \(x\in J'\). This structure is o-minimal by Remark~3.2 and non-levelled by Proposition~3.3. Is it exponentially bounded? A positive answer would give sparsity by \cite{MT} and a negative instance of the two-group question by Corollary~3.4, without requiring \(g\).

Proposition~3.3 gives a test for a negative answer to this growth question. For \(\Psi_B\), differentiation in the second variable at \(w_0\) gives \(\varphi(w)=B'(w_0)/B'(w)\). Thus the primitive \(b_1\) in Theorem~1 differs from \(B/B'(w_0)\) by a constant on a tail. Its Abel increment is \(1/B'(w_0)\), so the normalization \(b(w_0)=0\) gives \(b=B-n_0\) and \(b'=B'\) on that tail. Consequently, if this reduct defines an eventually differentiable \(f\) with \(f'\sim B'\), the reduct is not exponentially bounded and the orbit is not sparse. This is a sufficient test. We do not prove that such an \(f\) exists.

In the larger structure naming \(B\) itself the orbit is not sparse. Applying \(B-n_0\) gives the nonnegative integers, whose ratios with positive denominators are dense in the positive ray.

Theorem~2 poses a separate question. Even if the phase-removed structure is o-minimal, one must determine the growth of its unary functions and the slopes of its global scalar maps. The larger field used in the sufficient test of \S~4.1 has many more functions, so its growth and scalars cannot be assigned to the reduct. Neither route currently produces an unconditional counterexample.

\section*{AI assistance}
ChatGPT 6.3 Astra developed and checked the arguments, prepared this paper from an earlier joint draft, and revised the manuscript. Its contributions included the Pfaffian argument, Proposition~2.6, the sufficient test in \S~4.1 and the unit-increment and graph induction proof of Lemma~4.2. It rechecked Propositions~2.7 and 3.3, added the ratio argument under sparsity, checked the normalization in \S~5 and prepared the LaTeX source and PDF.

Claude Opus 5.6 and Gemini 3.1 Pro provided AI reviews of the joint draft and the separate manuscript, including the ratio argument, the application in \S~5 and the final formatting of the Markdown, LaTeX and PDF versions.

Claude proposed sparse interpolation, the term test, rigidity, the two-group implications, phase removal and the integer sparsity strategy. Claude's suggestions also included the obstruction in Proposition~2.7, the growth and integration arguments in Proposition~3.3, the test in \S~5 and clarifications of the interval and normalization conditions.

Gemini proposed the sampled derivative calculation and the derivative obstruction, discussed interpolation and growth, and identified a sign reversal in the explanation of the first increment and a missing coding detail for restricted analytic maps.
\end{document}